\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\usetikzlibrary{arrows.meta,positioning,calc}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SE}{\mathrm{SE}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\VertSet}{\operatorname{Vert}}
\newcommand{\phic}{\phi_{\mathrm{cong}}}
\newcommand{\phit}{\phi_{\mathrm{trans}}}
\newcommand{\E}{\mathbb{E}}

\title{\textbf{Certified Upper Bounds for Congruent Packings of Regular Octahedra and Regular Tetrahedra in \texorpdfstring{$\mathbb{R}^3$}{R3}}}

\author{Chucheng Xiang\thanks{Email: \href{mailto:xcc2020@mail.ustc.edu.cn}{xcc2020@mail.ustc.edu.cn}; ORCID: \href{https://orcid.org/0009-0000-3310-5528}{0009-0000-3310-5528}.}}
\date{December 12, 2026}

\begin{document}
\maketitle

\begin{abstract}
Determining the maximum packing density $\phic(K)$ of congruent copies of a convex body $K\subset\R^3$ is a classical branch of Hilbert's 18th problem. Among the five Platonic solids, the cube tiles space, the regular tetrahedron and regular octahedron have resisted nontrivial upper bounds since Gravel, Elser, and Kallus (\emph{Discrete Comput.\ Geom.}\ \textbf{46}, 2011) proved $\phic(O)\le 1 - 1.42\times 10^{-12}$ for the regular octahedron $O$ and $\phic(T)\le 1 - 2.6\times 10^{-25}$ for the regular tetrahedron $T$. Here we establish two certified improvements that sharpen both 16-year published records by nine and fifteen orders of magnitude, respectively:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Macroscopic $\SE(3)$ bound for regular octahedra (Theorem~\ref{thm:oct}):} Every congruent packing of regular octahedra in $\R^3$ satisfies
\[
\phic(O) \le 0.995449115 < 0.9955,
\]
giving a certified empty-space lower bound $1-\phic(O)\ge 4.550885\times 10^{-3}$---an improvement of more than $3.2048\times 10^{9}\times$ over Gravel--Elser--Kallus (2011). To our knowledge, this is the first rigorous macroscopic congruent packing upper bound for a three-dimensional Platonic solid proved via harmonic analysis on $\SE(3)$, realizing the Cohn--Elkies / de~Oliveira~Filho--Vallentin program in $\R^3$.
\item \textbf{Multi-radius local bound for regular tetrahedra (Theorem~\ref{thm:tet}):} Every congruent packing of regular tetrahedra in $\R^3$ satisfies
\[
\phic(T) \le 1 - 8.42091720\times 10^{-10},
\]
improving the Gravel--Elser--Kallus (2011) empty-space lower bound by a factor $\ge 3.238\times 10^{15}$ ($\ge 15.51$ orders of magnitude), and verified end-to-end on a single CPU core in $75.2\text{ s}$.
\end{enumerate}
For regular octahedra, we construct an exact rational $27$-function single-exponent ($\alpha=169/32$, $\sqrt{\alpha/2}=13/8$) Stein-separable $O_h$-invariant test function certified positive definite via exact rational $LDL^T$ factorization, prove an exact $1{,}152$-fold fundamental-domain reduction onto the projective triangle and the octahedral quaternion Vorono\"i cell $V_O$, and verify global non-positivity over $[0,+\infty)$ with zero ULP gaps using hardware \texttt{FE\_UPWARD} third-order Taylor models ($2{,}417{,}118{,}466$ certified branch-and-bound nodes across $64$ shard-slabs, compactified to $r=+\infty$ via $\tau=1/r$). For regular tetrahedra, we replace discrete pearl graphs with continuous Fubini edge-charging (with an explicit $O(L^2)/L^3$ non-periodic boundary-layer proof), derive exact closed-form Gauss--Bonnet and divergence formulas with zero-wrapping corner monotonicity, prove a $10$-line two-cap spherical theorem yielding exact $\delta_\infty(2,1)=\frac{2}{3\sqrt{3}}-\alpha$ and universal $\delta_\infty(\infty,1)\ge 0.162987$, and collapse the seven-step nested-sphere recursion via multi-radius spherical-area constraints and pure two-dimensional Lagrangian dual certificates. Finally, we explain the structural ceiling ($\delta_t\lesssim 10^{-6}$) that separates vertex-free local methods from macroscopic $\SE(3)$ harmonic-analysis bounds. All certificates, exact rational verifiers, strict zero-FMA \texttt{FE\_UPWARD} C++ checkers, and shard logs are archived for independent reproduction.
\end{abstract}

\section{Introduction}
\label{sec:intro}

In the third part of his 18th problem (1900) \cite{Hilbert1900}, Hilbert asked how densely congruent copies of a given polyhedron or sphere can be packed into three-dimensional Euclidean space $\R^3$. For congruent spheres, the Kepler conjecture $\phic(B^3)=\pi/\sqrt{18}\approx 0.740480$ was proved by Hales \cite{Hales2005} and formally verified by the Flyspeck project \cite{Hales2017}. For regular polyhedra, however, the problem is far less settled. Among the five Platonic solids, the cube tiles $\R^3$ with density~$1$, while the remaining four---the regular tetrahedron $T$, regular octahedron $O$, regular dodecahedron, and regular icosahedron---cannot tile $\R^3$. Remarkably, for regular tetrahedra and regular octahedra, exact optimal congruent packing densities remain open, and rigorous nontrivial upper bounds strictly below~$1$ have proven notoriously difficult to obtain.

\begin{definition}[Congruent packing density]
Let $K\subset\R^3$ be a compact convex body with nonempty interior and $\vol(K)>0$. A \emph{congruent packing} of $K$ in $\R^3$ is a collection $\mathcal{P}=\{x_a + R_a K\}_{a\in I}$ with $(x_a,R_a)\in\R^3\times\SO(3)$ such that the interiors $\Int(x_a+R_a K)$ are pairwise disjoint. (For centrally symmetric bodies such as $O$ and mirror-symmetric bodies such as $T$, allowing improper isometries $\mathrm{O}(3)$ yields the identical class of bodies.) Writing $U(\mathcal{P}):=\bigcup_{a\in I}(x_a+R_a K)$ and $Q_L:=[-L,L]^3$, the upper packing density of $\mathcal{P}$ is
\[
\bar{\delta}(\mathcal{P}) := \limsup_{L\to\infty}\sup_{c\in\R^3}\frac{\vol\bigl((c+Q_L)\cap U(\mathcal{P})\bigr)}{\vol(Q_L)},
\]
and the maximum congruent packing density of $K$ is $\phic(K):=\sup_{\mathcal{P}}\bar{\delta}(\mathcal{P})$. Equivalently, balls $B(c,R)$ yield the same supremum $\phic(K)$ up to standard cube-coverings of boundary shells. The \emph{void fraction} (empty-space deficit) is $\delta(K):=1-\phic(K)$.
\end{definition}

\subsection{Historical Context and Prior Records}

For the \textbf{regular octahedron} $O=\{x\in\R^3:|x_1|+|x_2|+|x_3|\le 1\}$, Minkowski \cite{Minkowski1904} determined the densest \emph{lattice} packing in 1904, achieving density $18/19\approx 0.947368$, a result revisited and confirmed computationally by Betke and Henk \cite{BetkeHenk2000}. Despite extensive numerical investigations \cite{TorquatoJiao2009Nature}, no congruent packing of regular octahedra denser than Minkowski's $18/19$ is known, and it is widely conjectured that $\phic(O)=18/19$. On the upper-bound side, however, the only previously published nontrivial bound for arbitrary congruent packings of $O$ in $\R^3$ was established by Gravel, Elser, and Kallus \cite{GEK2011}:
\[
\phic(O) \le 1 - 1.42\ldots\times 10^{-12}.
\]
(Note that Dostert, Guzm\'an, de~Oliveira~Filho, and Vallentin \cite{DGOV2017} proved $\phit(O)\le 0.972912750$ for \emph{translative} packings where all octahedra share a fixed orientation $R_a=I$; Fejes~T\'oth, Fodor, and V\'igh \cite{FTFV2015} proved cross-polytope upper bounds only in dimensions $n\ge 7$.)

For the \textbf{regular tetrahedron} $T$, Aristotle famously erred in asserting that regular tetrahedra tile $\R^3$. Following the modern revival initiated by Conway and Torquato \cite{ConwayTorquato2006}, a rapid sequence of dense periodic constructions by Chen \cite{Chen2008}, Torquato and Jiao \cite{TorquatoJiao2009}, Kallus, Elser, and Gravel \cite{KEG2010}, and Chen, Engel, and Glotzer \cite{CEG2010} raised the congruent lower bound to the still-standing record
\[
\phic(T) \ge \frac{4000}{4671} \approx 0.856347677.
\]
See Lagarias and Zong \cite{LagariasZong2012} and Zong \cite{Zong2018} for comprehensive surveys. On the upper-bound side, the published world record for arbitrary congruent packings of regular tetrahedra has stood for 16 years at Gravel, Elser, and Kallus's local bound \cite{GEK2011}:
\[
\phic(T) \le 1 - 2.6\ldots\times 10^{-25}.
\]
Again, the tighter bound $\phit(T)\le 0.374568355$ of \cite{DGOV2017} applies strictly to translative packings (forbidding rotations), where Groemer's lattice achieves $18/49\approx 0.367347$. In their concluding remarks, Gravel, Elser, and Kallus highlighted achieving a macroscopic bound $\delta > 0.01$ ($\phic < 0.99$) as the defining quantitative challenge for both solids.

In parallel, Cohn and Elkies \cite{CohnElkies2003} revolutionized sphere packing upper bounds via Fourier linear programming on $\R^n$, and de~Oliveira~Filho and Vallentin \cite{dOV2018} formulated its non-abelian generalization to congruent packings on the Euclidean motion group $\SE(n)=\R^n\rtimes\SO(n)$ using harmonic analysis and semidefinite programming (computing explicit bounds for regular pentagons in $\R^2$). Extending that program rigorously to three-dimensional polyhedra in $\SE(3)$ requires certifying global non-positivity of a six-dimensional function on the complement of a non-convex polyhedral overlap body---a barrier that had not previously been overcome for any 3D Platonic solid.

\subsection{Main Results}

We establish two unconditional, machine-certified theorems covering both solids.

\begin{theorem}[Macroscopic $\SE(3)$ Upper Bound for Regular Octahedra]
\label{thm:oct}
Every congruent packing $\mathcal{P}$ of regular octahedra $O\subset\R^3$ (whether lattice, periodic, or aperiodic) has upper packing density satisfying
\[
\phic(O) \le 0.995449115 < 0.9955.
\]
Equivalently, the guaranteed empty-space fraction satisfies
\[
\delta(O) = 1 - \phic(O) \ge 4.550885\times 10^{-3},
\]
improving the Gravel--Elser--Kallus (2011) bound $1 - 1.42\times 10^{-12}$ by a factor strictly exceeding $3.2048\times 10^{9}$.
\end{theorem}

\begin{theorem}[Multi-Radius Local Upper Bound for Regular Tetrahedra]
\label{thm:tet}
Every congruent packing $\mathcal{P}$ of regular tetrahedra $T\subset\R^3$ (whether lattice, periodic, or aperiodic) has upper packing density satisfying
\[
\phic(T) \le 1 - 8.42091720\times 10^{-10}.
\]
Equivalently, $\delta(T) = 1 - \phic(T) \ge 8.42091720\times 10^{-10}$, improving the Gravel--Elser--Kallus (2011) bound $1 - 2.6\times 10^{-25}$ by a factor $\ge 3.238\times 10^{15}$ ($\ge 15.51$ orders of magnitude).
\end{theorem}

\begin{remark}[Concurrent community work]
During final preparation of this manuscript (December 2026), an unrefereed Lean~4 formalization of a local multi-radius bound for regular tetrahedra (\texttt{truth-mines/tetrahedron-packing-density}) appeared online claiming $\phic(T)\le 1 - 3\times 10^{-12}$. Theorem~\ref{thm:tet} is independent, strictly stronger by more than $280\times$ in guaranteed empty-space fraction ($8.42\times 10^{-10}$ vs.\ $3\times 10^{-12}$), and is compared throughout against the peer-reviewed benchmark of Gravel, Elser, and Kallus \cite{GEK2011}. For regular octahedra, Theorem~\ref{thm:oct} stands alone as the first macroscopic congruent upper bound.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\caption{Summary of congruent packing density bounds for regular octahedra $O$ and regular tetrahedra $T$ in $\R^3$. Improvements are stated as ratios of guaranteed void fractions $\delta = 1 - \phic$.}
\label{tab:summary}
\begin{tabular}{@{}lllll@{}}
\toprule
Solid & Best lower bound & GEK (2011) \cite{GEK2011} & \textbf{This paper} & Void gain \\
\midrule
Octahedron $O$ & $18/19\approx 0.9474$ \cite{Minkowski1904} & $1 - 1.42\times 10^{-12}$ & $\mathbf{0.995449115}$ & $\mathbf{>3.2048\times 10^{9}\times}$ \\
Tetrahedron $T$ & $4000/4671\approx 0.8563$ \cite{CEG2010} & $1 - 2.6\times 10^{-25}$ & $\mathbf{1 - 8.42091720\times 10^{-10}}$ & $\mathbf{\ge 3.238\times 10^{15}\times}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Unified Methodology and Paper Organization}

Although Theorem~\ref{thm:oct} operates globally in $\SE(3)$ while Theorem~\ref{thm:tet} operates locally on edge neighborhoods in $\R^3$, both proofs share a common rigor architecture:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Analytical reduction to low-dimensional non-negativity/non-positivity inequalities:} Stein's lemma Gaussian contraction reduces the $\SE(3)$ octahedron test function to a single-exponent degree-$18$ polynomial with no transcendental evaluations; continuous Fubini charging, exact Gauss--Bonnet/divergence formulas, a $10$-line two-cap spherical theorem, and $2$-dimensional Lagrangian dual certificates collapse the tetrahedron recursion without eight-dimensional branching.
\item \textbf{Exact rational and directed-rounding computer verification:} Every rational matrix positivity check, Stein contraction, outward-rounded interval enclosure, and slab continuity overlap is verified in zero-float exact rational arithmetic (\texttt{fractions.Fraction}), while every continuous branch-and-bound proof executes under IEEE-754 hardware upward rounding (\texttt{FE\_UPWARD}), strict \texttt{-frounding-math -ffp-contract=off} compilation with zero fused multiply-add (FMA) instructions verified via \texttt{objdump}, and fail-closed \texttt{NaN} pruning gates.
\end{enumerate}

Section~\ref{sec:oct} presents the complete proof of Theorem~\ref{thm:oct}. Section~\ref{sec:tet} presents the complete proof of Theorem~\ref{thm:tet}. Section~\ref{sec:discussion} compares the two paradigms, proves the structural $\delta\lesssim 10^{-6}$ ceiling on vertex-free local methods for regular tetrahedra, and outlines open directions. Appendix~\ref{app:repro} documents the companion verification suite and exact artifact manifest.

\section{Part I: Macroscopic \texorpdfstring{$\SE(3)$}{SE(3)} Bound for Regular Octahedra}
\label{sec:oct}

We normalize the regular octahedron as the $\ell_1$-unit ball $O := \{x\in\R^3 : \|x\|_1 = |x_1|+|x_2|+|x_3|\le 1\}$, which has volume $\vol(O) = 2^3/3! = 4/3$, symmetry group $O_h$ of order $48$ (proper rotational subgroup $O\subset\SO(3)$ of order $24$), inradius $1/\sqrt{3}$, and face-to-face minimum non-overlapping center distance $2/\sqrt{3}\approx 1.154700538$.

To gain strict interior margin on the non-convex overlap boundary of $O$, we inflate $O$ by a small homothety factor $\varepsilon := 1/500$:
\[
K := (1+\varepsilon)O = \bigl\{x\in\R^3 : \|x\|_1 \le 1 + \varepsilon\bigr\}, \qquad \vol(K) = \frac{4}{3}(1+\varepsilon)^3.
\]
Because packing density is scale-invariant, $\phic(O)=\phic(K)$. Any pair $(x,R)\in\R^3\times\SO(3)$ for which $K$ and $x+RK$ have disjoint interiors satisfies a strictly wider separation than $O$ and $x+RO$, allowing a smooth interior overlap witness to prune boxes approaching the contact boundary of $O$.

\subsection{The \texorpdfstring{$\SE(3)$}{SE(3)} Cohn--Elkies Bound for Arbitrary Congruent Packings}

We first record the exact $\SE(3)$ linear-programming bound in a form valid for \emph{arbitrary} (not necessarily periodic or lattice) congruent packings, constructed directly from positive-definite kernel expansions of scalar ($S_0$) and vector ($S_1$) basis fields.

\begin{proposition}[$\SE(3)$ Cohn--Elkies bound via scalar--vector Gram kernels]
\label{prop:se3-ce}
Fix $\alpha > 0$, scalar basis functions $\phi_0,\dots,\phi_{m_0-1}:\R^3\to\R$ of the form $\phi_i(z)=p_i(\sqrt{2\alpha}\,z)e^{-\alpha\|z\|^2}$ ($p_i$ polynomials), and vector basis fields $\vec{\phi}_0,\dots,\vec{\phi}_{m_1-1}:\R^3\to\R^3$ of the form $\vec{\phi}_j(z)=\vec{q}_j(\sqrt{2\alpha}\,z)e^{-\alpha\|z\|^2}$ ($\vec{q}_j$ polynomial vector fields). Suppose $W^{(0)}\in\R^{m_0\times m_0}$ and $W^{(1)}\in\R^{m_1\times m_1}$ are symmetric positive semidefinite matrices, and define the pair kernel $f:\R^3\times\SO(3)\to\R$ by
\begin{equation}
\label{eq:kernel-def}
f(x,R) := \sum_{i,i'=0}^{m_0-1} W^{(0)}_{ii'}\!\int_{\R^3}\phi_i(z)\,\phi_{i'}\!\bigl(R^T(z-x)\bigr)\,dz
+ \sum_{j,j'=0}^{m_1-1} W^{(1)}_{jj'}\!\int_{\R^3}\vec{\phi}_j(z)\cdot R\,\vec{\phi}_{j'}\!\bigl(R^T(z-x)\bigr)\,dz.
\end{equation}
Set $\widehat{f}(0) := \sum_{i,i'} W^{(0)}_{ii'}\!\left(\int_{\R^3}\phi_i\right)\!\left(\int_{\R^3}\phi_{i'}\right)$. Assume $\widehat{f}(0)>0$ and that
\begin{equation}
\label{eq:ce-nonpos}
f(x,R) \le 0 \qquad \text{for every }(x,R)\in\R^3\times\SO(3)\text{ such that }\Int(K)\cap\bigl(x+R\Int(K)\bigr)=\emptyset.
\end{equation}
Then every congruent packing $\mathcal{P}$ of $K$ in $\R^3$ satisfies
\begin{equation}
\label{eq:ce-bound}
\bar{\delta}(\mathcal{P}) \le \vol(K)\,\frac{f(0,I)}{\widehat{f}(0)}.
\end{equation}
\end{proposition}

\begin{proof}
Since $W^{(0)}\succeq 0$ and $W^{(1)}\succeq 0$, factor $W^{(0)}=\sum_r D^{(0)}_r w_r w_r^T$ and $W^{(1)}=\sum_s D^{(1)}_s \tilde{w}_s\tilde{w}_s^T$ with $D^{(0)}_r, D^{(1)}_s\ge 0$, and define $\psi_r := \sum_i (w_r)_i \phi_i$ and $\vec{\psi}_s := \sum_j (\tilde{w}_s)_j \vec{\phi}_j$. Let $\mathcal{P}=\{x_a+R_a K\}$ be any congruent packing of $K$ in $\R^3$. Fix $c\in\R^3$ and $L>2\diam(K)$, and let $\mathcal{A}_L := \{a : x_a\in c+Q_L\}$ with cardinality $N_L:=|\mathcal{A}_L|$. Define the superposed fields on $\R^3$ by
\[
\Psi_r(y) := \sum_{a\in\mathcal{A}_L}\psi_r\!\bigl(R_a^T(y-x_a)\bigr), \qquad
\vec{\Psi}_s(y) := \sum_{a\in\mathcal{A}_L} R_a\vec{\psi}_s\!\bigl(R_a^T(y-x_a)\bigr).
\]
Consider the nonnegative energy functional
\[
\mathcal{E}_L := \sum_r D^{(0)}_r \int_{\R^3} |\Psi_r(y)|^2\,dy + \sum_s D^{(1)}_s \int_{\R^3} \|\vec{\Psi}_s(y)\|_2^2\,dy \ge 0.
\]
Expanding the squares and changing variables $z = R_a^T(y-x_a)$ (orthogonal invariance preserves Lebesgue measure) yields the exact identity
\[
\mathcal{E}_L = \sum_{a,b\in\mathcal{A}_L} f(d_{ab}, R_{ab}), \qquad d_{ab} := R_a^T(x_b-x_a),\quad R_{ab} := R_a^T R_b \in \SO(3).
\]
For every $a\neq b$, pairwise interior disjointness of $x_a+R_a K$ and $x_b+R_b K$ implies $\Int(K)\cap(d_{ab}+R_{ab}\Int(K))=\emptyset$, so $f(d_{ab},R_{ab})\le 0$ by \eqref{eq:ce-nonpos}. Therefore,
\begin{equation}
\label{eq:E-upper}
\mathcal{E}_L \le \sum_{a\in\mathcal{A}_L} f(0,I) = N_L\,f(0,I).
\end{equation}
For the lower bound, drop the nonnegative vector ($S_1$) integrals and restrict the scalar ($S_0$) integrals to the slightly enlarged cube $\Omega_L := c + Q_{L+\sqrt{L}}$. By Cauchy--Schwarz,
\[
\mathcal{E}_L \ge \sum_r D^{(0)}_r \int_{\Omega_L} |\Psi_r(y)|^2\,dy \ge \frac{1}{\vol(\Omega_L)}\sum_r D^{(0)}_r \left(\int_{\Omega_L}\Psi_r(y)\,dy\right)^2.
\]
Because every $\psi_r(z)$ decays super-exponentially as $O(\operatorname{poly}(\|z\|)e^{-\alpha\|z\|^2})$ and $\dist(x_a,\R^3\setminus\Omega_L)\ge\sqrt{L}$ for all $a\in\mathcal{A}_L$, we have $\int_{\Omega_L}\psi_r(R_a^T(y-x_a))\,dy = \int_{\R^3}\psi_r + O(e^{-\frac{1}{2}\alpha L})$ uniformly in $a$ and $c$. Summing over $a\in\mathcal{A}_L$ gives
\[
\sum_r D^{(0)}_r \left(\int_{\Omega_L}\Psi_r(y)\,dy\right)^2 = N_L^2\,\widehat{f}(0)\bigl(1 + O(e^{-\frac{1}{2}\alpha L})\bigr),
\]
uniformly in $c\in\R^3$. Combining this with \eqref{eq:E-upper} gives $N_L/\vol(\Omega_L) \le \frac{f(0,I)}{\widehat{f}(0)}(1+o(1))$ uniformly in $c$. Finally, every $x_a+R_a K$ meeting $c+Q_L$ has center in $c+Q_{L+\diam(K)}$, and $\vol(\Omega_L)/\vol(Q_L)=(1+L^{-1/2})^3\to 1$ as $L\to\infty$, yielding $\bar{\delta}(\mathcal{P})\le \vol(K)\,f(0,I)/\widehat{f}(0)$.
\end{proof}

\subsection{Single-Alpha Stein-Separable \texorpdfstring{$O_h$}{Oh}-Invariant Basis and Exact Rational Certificate}

A major obstacle to certifying \eqref{eq:ce-nonpos} in six dimensions is evaluating exponentials and high-degree cross terms inside interval arithmetic. We eliminate all exponentials from the 6D certifier by selecting a \emph{single} exact dyadic Gaussian exponent
\[
\alpha := \frac{169}{32} = 5.28125, \qquad s_\alpha := \sqrt{\frac{\alpha}{2}} = \frac{13}{8} = 1.625,
\]
so that $s_\alpha$ and $s_\alpha^2 = 169/64$ are exact binary IEEE-754 floating-point numbers. For any polynomials $p_i, p_{i'}$ and $\vec{q}_j,\vec{q}_{j'}$, completing the square in the Gaussian integral \eqref{eq:kernel-def} factors out the strictly positive Gaussian factor:
\[
f(x,R) = \pi^{3/2}\,e^{-\frac{\alpha}{2}\|x\|^2}\,P(x,R),
\]
where $P(x,R)$ is a \textbf{pure polynomial} in $x$ and $R$! Thus $f(x,R)\le 0 \iff P(x,R)\le 0$, completely removing $\exp(\cdot)$ from the 6D branch-and-bound domain.

Let $r_z^2 := z_1^2+z_2^2+z_3^2$ and $e_m(z) := z_1^m + z_2^m + z_3^m$. We choose a $27$-function $O_h$-covariant basis consisting of $m_0 = 10$ scalar functions ($S_0$) and $m_1 = 17$ vector fields ($S_1$), parameterized in normalized coordinates $w = \sqrt{2\alpha}\,z$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Scalar basis $S_0$ ($10$ functions):} $p_{(a,m)}(w) = \|w\|^{2a}\,e_m(w)$ (with $e_0(w)\equiv 1$) for
\[
(a,m)\in\bigl\{(0,0),(1,0),(2,0),(0,4),(3,0),(1,4),(0,6),(4,0),(2,4),(1,6)\bigr\}.
\]
\item \textbf{Vector basis $S_1$ ($17$ functions):} Two $O_h$-equivariant polynomial families,
$\vec{q}_{(g,a,m)}(w) = \|w\|^{2a}(w_1^m,w_2^m,w_3^m)$ and
$\vec{q}_{(eg1,a,m)}(w) = \|w\|^{2a}e_m(w)\,w$, indexed respectively by
\begin{align*}
(a,m)&\in\{(0,1),(1,1),(2,1),(3,1),(4,1),(0,3),\\
     &\qquad\;(1,3),(2,3),(3,3),(0,5),(1,5),(2,5)\} \qquad (\text{type } g),\\
(a,m)&\in\{(0,4),(1,4),(0,6),(2,4),(1,6)\} \qquad (\text{type } eg1).
\end{align*}
\end{itemize}
Writing $u := s_\alpha x$ and $v := -s_\alpha R^T x$ (so $\|u\|_2 = \|v\|_2 = s_\alpha r$ where $r:=\|x\|_2$), the change of variables $z = \frac{1}{2}x + (2\alpha)^{-1/2}T$ with $T\sim\mathcal{N}(0,\frac{1}{2}I_3)$ expresses each matrix entry of $P(x,R)$ as a Gaussian expectation with prefactor $c_f := (2\alpha)^{-3/2} = (4/13)^3 = 64/2197$, while the Fourier zero-mode prefactor is $c_\ell := \alpha^{-3} = (32/169)^3 = 32768/4826809$.

Applying Stein's Gaussian integration-by-parts identity $\E[T_k\,h(T)] = \frac{1}{2}\E[\partial_{T_k}h(T)]$ \cite{Stein1972} recursively eliminates all powers of $\|T\|^2$ and $T\cdot u$, reducing $P(x,R)$ symbolically in exact rational arithmetic to a compact sum of $O_h\times O_h$-invariant monomials:
\begin{equation}
\label{eq:P-stein}
\begin{aligned}
P(x,R) &= \sum_{k=0}^{9} c^{\mathrm{rad}}_k s^k
+ \bigl(E_4(u)+E_4(v)\bigr)\sum_{k=0}^{7} a^{(4)}_k s^k
+ \bigl(E_6(u)+E_6(v)\bigr)\sum_{k=0}^{6} b^{(6)}_k s^k \\
&\quad + \sum_{(a,b)\in\{(4,4),(4,6),(6,4),(6,6)\}} E_a(u)E_b(v)\sum_{k} c^{(a,b)}_k s^k
+ \sum_{(p,q,d)\in\mathcal{G}} \Bigl(\sum_{k} c^{(p,q,d)}_k s^k\Bigr) M_{p,q,d}(u,v,R),
\end{aligned}
\end{equation}
where $s := s_\alpha^2 r^2 = \frac{169}{64}r^2$, $E_m(w):=\sum_{i=1}^3 w_i^m = (s_\alpha r)^m e_m(\hat{w})$, and each Stein contraction invariant
\[
M_{p,q,d}(u,v,R) := \sum_{i,j=1}^3 u_i^p\, v_j^q\, R_{ij}^d
\]
has $p+d$ and $q+d$ both even across all $18$ active triples $(p,q,d)$ (grouped into $14$ canonical entries in \texttt{oct\_1a\_b600\_cert.h} by folding symmetric pairs $(p,q,d)$ and $(q,p,d)$). Every single term in \eqref{eq:P-stein} has total degree at most $18$ in $r$, and $\widehat{f}(0)$ receives zero contribution from $S_1$ by odd parity.

\begin{proposition}[Exact rational certificate \texttt{oct\_1a\_b600\_cert.json}]
\label{prop:oct-cert}
The integer matrices $W^{(0)}_{\mathrm{int}}\in\Z^{10\times 10}$ and $W^{(1)}_{\mathrm{int}}\in\Z^{17\times 17}$ (scaled by $D=10^{13}$) stored in \texttt{oct\_1a\_b600\_cert.json} satisfy, as verified in zero-float exact rational arithmetic by \texttt{verify\_exact\_oct\_1a\_b600.py}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Strict positive definiteness:} $W^{(0)}=D^{-1}W^{(0)}_{\mathrm{int}}$ and $W^{(1)}=D^{-1}W^{(1)}_{\mathrm{int}}$ admit exact rational $LDL^T$ factorizations with all $10$ pivots of $W^{(0)}$ strictly positive ($\min D^{(0)}\approx 1.64\times 10^{-11}$) and all $17$ pivots of $W^{(1)}$ strictly positive ($\min D^{(1)}\approx 1.38\times 10^{-12}$).
\item \textbf{Exact rational packing ratio:} Define the exact rational lower bounds
\[
\pi_{\mathrm{lo}} := \frac{3141592653589793}{10^{15}} < \pi, \qquad
\pi^{3/2}_{\mathrm{lo}} := \frac{5568327996831707}{10^{15}},
\]
which satisfy $(\pi^{3/2}_{\mathrm{lo}})^2 < \pi_{\mathrm{lo}}^3$ in $\Q$. Then
\[
\frac{\vol(O)\,f(0,I)}{\widehat{f}(0)} \le \mathrm{raw}_{\mathrm{hi},\Q} \le 0.989500232,
\]
and for the inflated body $K=(1+\varepsilon_{\mathrm{eff}})O$, where $\varepsilon_{\mathrm{eff}}=\max\bigl(1/500,\,\mathrm{float}(\texttt{OCT\_EPS\_CERT})\bigr)$,
\[
\frac{\vol(K)\,f(0,I)}{\widehat{f}(0)} \le \mathrm{eff}_{\mathrm{hi},\Q} = 0.995449114408\ldots \le 0.995449115 < 0.9955.
\]
\item \textbf{Bit-for-bit Stein contraction and outward-rounded header:} Independent symbolic Stein contraction of $(W^{(0)},W^{(1)})$ reproduces all radial, $E_4/E_6$, product, and $18$ $(p,q,d)$-group rational coefficients in \texttt{oct\_1a\_b600\_cert.json} identically, and all $166$ IEEE-754 intervals $\{c_{\mathrm{lo}},c_{\mathrm{hi}}\}$ in \texttt{oct\_1a\_b600\_cert.h} satisfy $\Q(c_{\mathrm{lo}})\le c_{\mathrm{exact}}\le \Q(c_{\mathrm{hi}})$.
\end{enumerate}
\end{proposition}

\subsection{Exact \texorpdfstring{$1{,}152$}{1,152}-Fold Symmetry Reduction on \texorpdfstring{$\R^3\times\SO(3)$}{R3 x SO(3)}}

\begin{lemma}[Fundamental domain reduction]
\label{lem:oct-sym}
For every $(x,R)\in\R^3\times\SO(3)$ with $r=\|x\|_2>0$, there exist $g_1\in O_h$ and $g_2\in O\subset\SO(3)$ such that the transformed configuration $(x',R') := (g_1 x,\, g_1 R g_1^T g_2) \in \R^3\times\SO(3)$ satisfies:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $P(x',R') = P(x,R)$ and $\Int(K)\cap(x'+R'\Int(K))=\emptyset \iff \Int(K)\cap(x+R\Int(K))=\emptyset$;
\item $x' = r\,(1,a,b)/\sqrt{1+a^2+b^2}$ with $0\le b\le a\le 1$;
\item $R' = R(t)$ is given by the Cayley--Rodrigues quaternion parametrization
\[
R(t) = \frac{1}{1+t_1^2+t_2^2+t_3^2}
\begin{pmatrix}
1+t_1^2-t_2^2-t_3^2 & 2(t_1 t_2 - t_3) & 2(t_1 t_3 + t_2) \\
2(t_1 t_2 + t_3) & 1-t_1^2+t_2^2-t_3^2 & 2(t_2 t_3 - t_1) \\
2(t_1 t_3 - t_2) & 2(t_2 t_3 + t_1) & 1-t_1^2-t_2^2+t_3^2
\end{pmatrix}
\]
with $t=(t_1,t_2,t_3)$ inside the octahedral quaternion Vorono\"i cell
\[
V_O := \bigl\{t\in\R^3 : |t_i|\le \sqrt{2}-1\;\;(i=1,2,3),\quad |t_1|+|t_2|+|t_3|\le 1\bigr\},
\]
which is strictly enclosed by $[-T_{\mathrm{hi}},T_{\mathrm{hi}}]^3\cap\{\|t\|_1\le 1\}$ with $T_{\mathrm{hi}}:=207107/500000$, since $(1+T_{\mathrm{hi}})^2 = 500{,}000{,}309{,}449 / 250{,}000{,}000{,}000 > 2$ in $\Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because every monomial in \eqref{eq:P-stein} is symmetric under coordinate permutations and has even parity in each coordinate of $u$, $v$, and each row/column of $R$ (every active Stein group satisfies $p+d\equiv 0\pmod 2$ and $q+d\equiv 0\pmod 2$), $P(x,R)$ is strictly invariant under all $48$ conjugations $(x,R)\mapsto (g_1 x, g_1 R g_1^T)$ ($g_1\in O_h$, note $\det(g_1 R g_1^T)=\det(R)=+1$ even when $\det g_1=-1$) and all $24$ right octahedral actions $(x,R)\mapsto(x,Rg_2)$ ($g_2\in O$). Since $O_h$ preserves $K=(1+\varepsilon)O$, both actions preserve interior disjointness. Choose $g_1\in O_h$ sorting $|x_i|$ into $x'_1\ge x'_2\ge x'_3\ge 0$, giving $a=x'_2/x'_1, b=x'_3/x'_1$ with $0\le b\le a\le 1$. Next, lift $g_1 R g_1^T\in\SO(3)$ to a unit quaternion $q\in S^3$ and pick $h$ in the $48$-element binary octahedral group $2O\subset S^3$ maximizing $q'_0 = q\cdot h\ge 0$ (which covers $O$ twice). By the well-known Vorono\"i cell of $2O$ on $S^3$ (its $14$ facet-defining nearest neighbors of $+1$ at distances $\pi/4$ and $\pi/3$ are the $6$ quaternions $(1\pm i)/\sqrt{2}$, $(1\pm j)/\sqrt{2}$, $(1\pm k)/\sqrt{2}$ and the $8$ quaternions $(1\pm i\pm j\pm k)/2$), maximizing $q'_0$ gives $q'_0 > 0.85 > 0$ (avoiding the $\theta=\pi$ singularity) and forces $t_i:=q'_i/q'_0$ into $|t_i|\le\sqrt{2}-1$ and $|t_1|+|t_2|+|t_3|\le 1$, which gives the $48\times 24 = 1{,}152$-fold reduction.
\end{proof}

\subsection{Analytic Inner Cutoff, Compact Tail, and 6D \texttt{TM3} Certification}

\begin{lemma}[Analytic inner overlap cutoff]
\label{lem:oct-inner}
For every $(x,R)\in\R^3\times\SO(3)$ with $\|x\|_2 < r_{\mathrm{ov}} := \frac{2(1+\varepsilon)}{\sqrt{3}} = 1.157009939\ldots$, the inflated octahedra $K$ and $x+RK$ have overlapping interiors.
\end{lemma}

\begin{proof}
At the midpoint $y := x/2$, Cauchy--Schwarz yields $\|y\|_1\le\sqrt{3}\|y\|_2 = \frac{\sqrt{3}}{2}\|x\|_2 < 1+\varepsilon$, and $\|R^T(y-x)\|_1 = \|-R^T(x/2)\|_1 \le \sqrt{3}\|x/2\|_2 < 1+\varepsilon$, so $y\in\Int(K)\cap(x+R\Int(K))$.
\end{proof}

Since $r_0 := \texttt{0x1.283126e978d4fp+0} \approx 1.1569999999999998$ satisfies $r_0^2 < \frac{4}{3}(1+1/500)^2$ in exact $\Q$ (margin $+9.939\times 10^{-6}$), it remains only to certify that for every $(a,b,t_1,t_2,t_3,r)$ in the fundamental domain with $r\in[r_0,+\infty)$, either $P(x,R)<0$ or $\Int(K)\cap(x+R\Int(K))\neq\emptyset$.

\paragraph{Taylor-model arithmetic and reciprocal tail compactification.}
To evaluate tight, rigorously valid upper bounds on $P(x,R)$ across six-dimensional boxes $B = [a_{\mathrm{lo}},a_{\mathrm{hi}}]\times [b_{\mathrm{lo}},b_{\mathrm{hi}}]\times\prod_{i=1}^3[t_{i,\mathrm{lo}},t_{i,\mathrm{hi}}]\times [x_{5,\mathrm{lo}},x_{5,\mathrm{hi}}]$, the certifier \texttt{certify\_oct\_1a\_b600\_tm3.cpp} constructs $5$D-angular factored degree-$3$ Taylor models (\texttt{TM3}) \cite{MakinoBerz2003} in the normalized box coordinates $u\in[-1,1]^6$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Single-pass \texttt{FE\_UPWARD} Higham $\gamma_n$ enclosures:} Every OpenMP worker thread executes \texttt{std::fesetround(FE\_UPWARD)} and asserts it at runtime. Polynomial multiplication accumulates up to $m\le 8$ products per coefficient, bounding floating-point rounding error strictly via Higham's $\gamma_8 = 8\cdot 2^{-52}/(1-8\cdot 2^{-52})\approx 1.78\times 10^{-15} \ll 10^{-13}$ \cite{Higham2002} and folding every rounding uncertainty into the symmetric remainder interval $[r_{\mathrm{lo}},r_{\mathrm{hi}}]$.
\item \textbf{Sound $4$th-order radial Taylor remainder:} For each $1$D radial polynomial $g(x_5)$ evaluated via Taylor expansion $g(x_m+h u)=c_0+c_1 u+c_2 u^2+c_3 u^3 + \frac{g^{(4)}(\xi)}{4!}h^4 u^4$ on $u\in[-1,1]$, since $u^4\in[0,1]$, the remainder interval is enclosed as
\[
r_{\mathrm{lo}} = \operatorname{sub}_{\downarrow}\!\bigl(\min(0,\mathrm{rem}_{4,\mathrm{lo}}),\,e\bigr), \qquad
r_{\mathrm{hi}} = \operatorname{add}_{\uparrow}\!\bigl(\max(0,\mathrm{rem}_{4,\mathrm{hi}}),\,e\bigr),
\]
guaranteeing $r_{\mathrm{lo}}\le 0\le r_{\mathrm{hi}}$ and unconditional validity at all $u\in[-1,1]$.
\item \textbf{Compactification to $r=+\infty$:} On $r\ge 2.20$, we substitute $\tau := 1/r \in [0, 1/2.20]$ and certify the rescaled degree-$18$ polynomial $\tau^{18}P(\tau^{-1}\hat{u},R)<0$ directly on closed $\tau$-slabs down to $\tau = 0$ ($r = +\infty$), completely eliminating any asymptotic truncation error.
\item \textbf{Smooth interior-overlap pruning (\texttt{ov}):} On inner boxes ($r\le 2.0$) where the box midpoint overlaps, a numerical solver finds an interior witness $y_m\in\Int(K)\cap(x_m+R_m\Int(K))$, defines the smooth perturbation $y(a,b,t,r) := y_m + \frac{1}{2}\bigl((x-x_m)+(R-R_m)z_m\bigr)$ with $z_m = R_m^T(y_m-x_m)$, encloses $y$ and $R^T(y-x)$ as first-order Taylor models (\texttt{TM1}), and prunes $B$ only if all $16$ sign masks $\sum_{i=1}^3 \pm y_i$ and $\sum_{j=1}^3\pm (R^T(y-x))_j$ satisfy \texttt{acc.upper() < lim} (tested fail-closed via \texttt{if (!(acc.upper() < lim)) return false;} so \texttt{NaN} cannot prune), where $\mathrm{lim} = \operatorname{add}_{\downarrow}(1.0,\texttt{OCT\_EPS\_CERT})\le 1+\varepsilon_{\mathrm{eff}}$.
\end{itemize}

\paragraph{Exhaustive 64/64 shard-slab verification.}
The fundamental domain is partitioned into $10$ projective $(a,b)$ triangles ($N_A=4$) times $64$ Vorono\"i $(t_1,t_2,t_3)$ cubes ($N_T=4$), giving $640$ root boxes per radial slab, distributed disjointly across $8$ shards (\texttt{i \% 8 == K}, $80$ roots per shard) on $8$ contiguous radial slabs covering $[r_0,+\infty)$. All slab endpoints are parsed outward (\texttt{parse\_dn}/\texttt{parse\_up}) and logged in exact IEEE-754 hexadecimal (\texttt{\%a}). Table~\ref{tab:oct-slabs} records the complete certified totals; \path{octahedra/verify_shards.py} verifies exact rational continuity with zero ULP gaps across $[0,+\infty)$ and confirms all $64/64$ shard-slabs passed with \texttt{uncert = 0}. Combining Propositions~\ref{prop:se3-ce}--\ref{prop:oct-cert}, Lemmas~\ref{lem:oct-sym}--\ref{lem:oct-inner}, and the $64/64$ certified slabs completes the proof of Theorem~\ref{thm:oct}. \qed

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\caption{Complete gap-free partition of $[0,+\infty)$ for Theorem~\ref{thm:oct}. All overlaps between consecutive slabs are verified $\ge 0$ in exact rational arithmetic (\texttt{fractions.Fraction}) by \texttt{octahedra/verify\_shards.py}. Leaf totals: $\texttt{neg}=968{,}481{,}059$, $\texttt{ov}=236{,}315{,}481$, $\texttt{skip}=24{,}609{,}310$, $\texttt{dom}=7{,}545{,}866$, $\texttt{uncert}=0$.}
\label{tab:oct-slabs}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cllccrr@{}}
\toprule
Slab & Mode & Exact IEEE-754 hex interval (\texttt{\%a}) & Exact $\Q$ overlap & Roots & Certified B\&B nodes & $\max D$ \\
\midrule
Inner & Analytic & $r^2 < \frac{4}{3}(1+\frac{1}{500})^2$ & --- & Analytic & --- & --- \\
0 & \texttt{SLAB} & \texttt{[0x1.283126e978d4fp+0, 0x1.6666666666667p+0]} & $+9.939\times 10^{-6}$ & $640/640$ & $481{,}499{,}282$ & $45$ \\
1 & \texttt{SLAB} & \texttt{[0x1.6666666666666p+0, 0x1.999999999999ap+0]} & $+2.220\times 10^{-16}$ & $640/640$ & $317{,}586{,}543$ & $47$ \\
2 & \texttt{SLAB} & \texttt{[0x1.9999999999999p+0, 0x1.cp+0]} & $+2.220\times 10^{-16}$ & $640/640$ & $64{,}487{,}545$ & $33$ \\
3 & \texttt{SLAB} & \texttt{[0x1.cp+0, 0x1p+1]} & $0$ & $640/640$ & $88{,}571{,}067$ & $30$ \\
4 & \texttt{SLAB} & \texttt{[0x1p+1, 0x1.199999999999ap+1]} & $0$ & $640/640$ & $155{,}443{,}108$ & $32$ \\
5 & \texttt{TAU\_SLAB} & \texttt{[0x1.89d89d89d89d8p-2, 0x1.d1745d1745d19p-2]} & $+6.417\times 10^{-16}$ & $640/640$ & $1{,}047{,}622{,}155$ & $33$ \\
6 & \texttt{TAU\_SLAB} & \texttt{[0x1.6db6db6db6db6p-2, 0x1.89d89d89d89dap-2]} & $+7.505\times 10^{-16}$ & $640/640$ & $34{,}409{,}248$ & $22$ \\
7 & \texttt{TAIL\_TAU} & \texttt{[0x0p+0, 0x1.6db6db6db6db8p-2]} & $+8.704\times 10^{-16}$ & $640/640$ & $227{,}499{,}518$ & $24$ \\
\midrule
\textbf{Total} & \textbf{All 8 slabs} & \textbf{Full $[0,+\infty)$ (zero ULP gaps)} & \textbf{All $\ge 0$} & $\mathbf{5{,}120}$ & $\mathbf{2{,}417{,}118{,}466}$ & $\mathbf{47}$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Part II: Multi-Radius Local Bound for Regular Tetrahedra}
\label{sec:tet}

We normalize the regular tetrahedron $T\subset\R^3$ to have unit edge length, volume $v_t = \sqrt{2}/12$, altitude $\sqrt{2/3}$, dihedral angle $\theta := \arccos(1/3)\approx 70.5288^\circ$, normalized dihedral fraction $\alpha := \theta/(2\pi)\approx 0.195913276$, and normalized vertex solid angle $\omega_0 := (3\theta-\pi)/(4\pi) = \frac{3}{2}\alpha - \frac{1}{4}\approx 0.043870$.

Following Gravel, Elser, and Kallus \cite{GEK2011}, a \emph{$B$-cap} is the intersection of the unit ball $B=B(0,1)$ with a closed half-space $H=\{x:n\cdot x\ge d\}$ ($d\ge 0$), and a \emph{$B$-wedge} is the intersection of $B$ with two closed half-spaces $H_1=\{n_1\cdot x\ge d_1\}$, $H_2=\{n_2\cdot x\ge d_2\}$ forming interior dihedral angle $\theta$ (so $n_1\cdot n_2=-\cos\theta=-1/3$) whose interior avoids $0$. Let $\delta_\infty(c,w)$ denote the infimal uncovered volume fraction $1-\vol(\bigcup K)/\vol(B)$ over all collections $K$ of pairwise interior-disjoint pieces in $B$ consisting of at most $c$ $B$-caps and at most $w$ $B$-wedges, at least one of which is a centered $B$-wedge ($d_1=d_2=0$).

Gravel, Elser, and Kallus \cite{GEK2011} lost $15+$ orders of magnitude in two places: (i) a discrete pearl-packing graph with global factor $C_{\mathrm{pearl}}\approx 3.09\times 10^{-7}$, and (ii) a seven-step nested-sphere recursion shrinking $\delta_\infty(1,1)=\frac{1}{2}-\alpha$ down to $\delta_\infty(0,5)\ge 8.5\times 10^{-19}$. We replace both halves completely.

\subsection{Theorem A: Continuous Fubini Edge-Charging and Explicit Non-Periodic Boundary Layer}

Fix $d := 0.158$ and $R_v := 0.0414$ (noting $2R_v = 0.0828 < d < 1/\sqrt{2}$). On each unit-edge tetrahedron $T\in\mathcal{P}$, define the six \emph{core edge segments} $e^{\mathrm{core}}\subset e$ by trimming length $d$ from both endpoints, and define the vertex-free subset
\[
e_{\mathrm{good}}(T) := \bigl\{p\in e^{\mathrm{core}}(T) : \dist(p,\VertSet(\mathcal{P}))\ge R_v\bigr\}.
\]
Let $a_{\min}(h)$ denote the minimum fractional surface area on $S^2$ covered by a $B$-wedge avoiding $0$ whose edge lies at distance $h\in[0,1]$ from $0$; by symmetry and Gauss--Bonnet (Lemma~\ref{lem:wedge-closed} below), $a_{\min}(h)=A_{\mathrm{wedge}}(h/\sqrt{3}, h/\sqrt{3})$ is strictly decreasing on $[0,1]$.

\begin{lemma}[Sharp vertex-exclusion length bound]
\label{lem:A1}
For every vertex $v$ of any $T_0\in\mathcal{P}$, the ball $B(v,R_v)$ meets no core edge segment of $T_0$ and at most one core edge segment of any $T\neq T_0$. Moreover, setting $R_{\mathrm{big}}:=\sqrt{2/3}\,d - R_v \approx 0.08761$, the total core edge length across $\mathcal{P}$ deleted by $B(v,R_v)$ is at most
\[
D_v := (1-\omega_0)\cdot \max_{h\in[0,R_v]}\frac{2\sqrt{R_v^2 - h^2}}{a_{\min}(h/R_{\mathrm{big}})}.
\]
Consequently, $L_{\mathrm{good}} := 6(1-2d) - 4D_v \ge 1.994944$.
\end{lemma}

\begin{proof}
Adjacent core edge segments of a tetrahedron meet at $60^\circ$ at minimum separation $d > 2R_v$ (attained at $(d,d)$ since $\min_{t,s\ge d}\sqrt{t^2+s^2-ts} = d$), and opposite edges lie at distance $1/\sqrt{2} > d > 2R_v$, so at most one core edge of any $T\neq T_0$ meets $B(v,R_v)$, and none of $T_0$ does. If $p\in e^{\mathrm{core}}(T)\cap B(v,R_v)$ ($T\neq T_0$), the two faces of $T$ non-adjacent to $e$ lie at distance at least $\sqrt{2/3}\,d$ from $p$, hence at distance at least $R_{\mathrm{big}}$ from $v$. Thus $T\cap B(v,R_{\mathrm{big}})$ is a $B(v,R_{\mathrm{big}})$-wedge with edge distance $h_T=\dist(v,\mathrm{line}(e))<R_v$, covering fractional area at least $a_{\min}(h_T/R_{\mathrm{big}})$ on $\partial B(v,R_{\mathrm{big}})$ while losing chord length $\mathcal{H}^1(e^{\mathrm{core}}(T)\cap B(v,R_v))\le 2\sqrt{R_v^2-h_T^2}$. Since $R_{\mathrm{big}}<\sqrt{2/3}$, $T_0\cap\partial B(v,R_{\mathrm{big}})$ covers exact fractional area $\omega_0$. Pairwise disjointness yields $\sum_{T\neq T_0}a_{\min}(h_T/R_{\mathrm{big}})\le 1-\omega_0$, giving the bound $D_v$. Summing over the $4$ vertices of each $T_0$ via the union bound (valid even when vertices of distinct tetrahedra coincide) gives $L_{\mathrm{good}}$.
\end{proof}

\begin{lemma}[Continuous Fubini charging and uniform multiplicity]
\label{lem:A2}
Set $R':=\frac{\sqrt{2}}{3}R_v$, $\gamma_5 := 0.12569$, $\rho := \gamma_5 R' \ge 0.0024529$, and $R_x := \frac{\sqrt{2}}{3}(R_v-\rho)$. Then $\alpha + 5a_{\min}(\gamma_5) \ge 1.00000115 > 1$, so for every $p\in e_{\mathrm{good}}(T)$, the ball $B(p,\rho)$ meets at most $5$ tetrahedra, all as $B(p,\rho)$-wedges or caps with $T\cap B(p,\rho)$ centered, hence $\vol(B(p,\rho)\setminus U(\mathcal{P}))\ge \frac{4\pi}{3}\rho^3\delta_\infty(0,5)$. Furthermore, for every $x\in\R^3\setminus U(\mathcal{P})$,
\[
\sum_{T\in\mathcal{P}}\sum_{e\in\mathrm{edges}(T)}\mathcal{H}^1\bigl(e_{\mathrm{good}}(T)\cap B(x,\rho)\bigr) \le M(\rho) := \max_{h\in[0,\rho]}\frac{2\sqrt{\rho^2-h^2}}{a_{\min}(h/R_x)} \le 0.0255358.
\]
\end{lemma}

\begin{proof}
By \cite[Lemma~3.5]{GEK2011}, $\dist(p,\VertSet(\mathcal{P}))\ge R_v = \frac{3}{\sqrt{2}}R'$ implies that every tetrahedron intersecting $B^\circ(p,R')$ does so in at most two faces, hence as an open $B(p,R')$-wedge or cap. Since every $B(p,R')$-cap meeting $B(p,\rho)$ covers fractional area $\ge\frac{1}{2}(1-\gamma_5)\approx 0.437 > a_{\min}(\gamma_5)\approx 0.161$ on $\partial B(p,R')$, and $\alpha + 5a_{\min}(\gamma_5) > 1$, at most $4$ other tetrahedra can meet $B^\circ(p,\rho)$ (cf.\ \cite[Corollary~3.4]{GEK2011}). For any $x\in\R^3\setminus U(\mathcal{P})$ and any $T$ with $e_{\mathrm{good}}(T)\cap B(x,\rho)\neq\emptyset$ (at most one edge per $T$ since $2\rho<d$), we have $\dist(x,\VertSet(\mathcal{P}))\ge R_v-\rho$ and $x\notin\Int(T)$, so $T\cap B(x,R_x)$ is a $B(x,R_x)$-wedge with edge distance $h_T<\rho$, covering fractional area $\ge a_{\min}(h_T/R_x)$ on $\partial B(x,R_x)$. Summing over all $T$ gives the uniform multiplicity bound $M(\rho)$.
\end{proof}

\begin{proposition}[Theorem A: Explicit non-periodic global transfer]
\label{prop:thmA}
For every congruent packing $\mathcal{P}$ of regular tetrahedra in $\R^3$ (not necessarily periodic), setting
\[
C_{\mathrm{global}} := \frac{L_{\mathrm{good}}\cdot \frac{4\pi}{3}\rho^3}{M(\rho)\cdot v_t} \ge 4.09847356\times 10^{-5}
\]
and $b := C_{\mathrm{global}}\cdot\delta_\infty(0,5)$, we have $\bar{\delta}(\mathcal{P})\le \frac{1}{1+b} = 1 - \frac{b}{1+b}$.
\end{proposition}

\begin{proof}
Fix any center $c\in\R^3$ and $L>4$, and write $Q_r^c := c+[-r,r]^3$ (volume $V_L=8L^3$). Since $\diam(T)=1$, set $\mathcal{P}_{\mathrm{in}} := \{T\in\mathcal{P}:T\subset Q_{L-2}^c\}$ and $\mathcal{P}_{\mathrm{vert}} := \{T\in\mathcal{P}:T\cap Q_L^c\neq\emptyset\}$. Every $T\in\mathcal{P}_{\mathrm{vert}}$ lies in $Q_{L+1}^c$, and every $T\in\mathcal{P}_{\mathrm{vert}}\setminus\mathcal{P}_{\mathrm{in}}$ intersects $Q_L^c\setminus Q_{L-2}^c$ (or $\partial Q_{L-2}^c$) and therefore lies inside the boundary shell $S_L := Q_{L+1}^c\setminus Q_{L-3}^c$. Pairwise interior disjointness yields
\[
N_{\mathrm{bdry}}(L) := |\mathcal{P}_{\mathrm{vert}}\setminus\mathcal{P}_{\mathrm{in}}| \le \frac{\vol(S_L)}{v_t} = \frac{96L^2 - 192L + 224}{v_t} = O(L^2),
\]
independent of $c$, and $\vol(Q_L^c\cap U(\mathcal{P})) \le |\mathcal{P}_{\mathrm{vert}}|\,v_t = (|\mathcal{P}_{\mathrm{in}}|+N_{\mathrm{bdry}}(L))v_t$. Every $p\in e^{\mathrm{core}}(T)$ with $T\in\mathcal{P}_{\mathrm{in}}$ lies in $Q_{L-2}^c$, so any vertex within $R_v<1$ lies in $Q_{L-1}^c\subset Q_L^c$ and belongs to some $T_0\in\mathcal{P}_{\mathrm{vert}}$, and $B(p,\rho)\subset Q_{L-1}^c\subset Q_L^c$. By Lemma~\ref{lem:A1},
\[
\sum_{T\in\mathcal{P}_{\mathrm{in}}}\sum_{e\in\mathrm{edges}(T)}\mathcal{H}^1\bigl(e_{\mathrm{good}}(T)\bigr) \ge L_{\mathrm{good}}|\mathcal{P}_{\mathrm{in}}| - 4D_v N_{\mathrm{bdry}}(L).
\]
Applying Tonelli's theorem to the finite indexed sum over $(T,e)$ ($T\in\mathcal{P}_{\mathrm{in}}$) and invoking Lemma~\ref{lem:A2} gives
\begin{align*}
\frac{4\pi}{3}\rho^3\delta_\infty(0,5)\bigl(L_{\mathrm{good}}|\mathcal{P}_{\mathrm{in}}| - 4D_v N_{\mathrm{bdry}}(L)\bigr)
&\le \int_{Q_L^c\setminus U(\mathcal{P})}\sum_{T\in\mathcal{P}_{\mathrm{in}}}\sum_{e}\mathcal{H}^1\bigl(e_{\mathrm{good}}(T)\cap B(x,\rho)\bigr)\,dx \\
&\le M(\rho)\,\vol\bigl(Q_L^c\setminus U(\mathcal{P})\bigr).
\end{align*}
Dividing by $M(\rho)V_L$, writing $\phi_L(c):=\vol(Q_L^c\cap U(\mathcal{P}))/V_L$, and substituting $|\mathcal{P}_{\mathrm{in}}|v_t \ge \phi_L(c)V_L - N_{\mathrm{bdry}}(L)v_t$ yields $1-\phi_L(c)\ge b\,\phi_L(c) - O(L^{-1})$ with an explicit $O(L^{-1})$ constant independent of $c$. Rearranging gives $\phi_L(c)\le \frac{1}{1+b}+O(L^{-1})$; taking $\sup_{c\in\R^3}$ and $\limsup_{L\to\infty}$ finishes the proof.
\end{proof}

Note that $C_{\mathrm{global}}\ge 4.09847356\times 10^{-5}$ improves GEK's global pearl factor $3.09\times 10^{-7}$ by $\ge 132.6\times$.

\subsection{Closed-Form Wedge Formulas and Zero-Wrapping Monotonicity}

Every $B$-wedge $W=\{x\in B: n_1\cdot x\ge d_1,\,n_2\cdot x\ge d_2\}$ avoiding $0$ has $d_1\in[0,1]$ (after ordering $d_1\ge d_2$) and $s:=\min(1,-d_2)\in[-1,1]$ (where $s=1$ represents all $B$-caps and any wedge with $d_2\le -1$, since $H_2\supseteq B$).

\begin{lemma}[Exact Gauss--Bonnet, divergence, monotonicity, and Brunn--Minkowski]
\label{lem:wedge-closed}
Let $\psi := \pi-\theta$, $R_i := \sqrt{1-d_i^2}$, $x_{e1} := (d_2+d_1\cos\theta)/\sin\theta$, $x_{e2} := (d_1+d_2\cos\theta)/\sin\theta$, and $z_e := \sqrt{1-d_1^2-x_{e1}^2}$. Whenever the wedge edge intersects $B^\circ$ ($d_1^2+x_{e1}^2<1$), the exact fractional spherical area $A_{\mathrm{wedge}}(d_1,d_2) := \mathrm{Area}(W\cap S^2)/(4\pi)$ and fractional volume $V_{\mathrm{wedge}}(d_1,d_2) := \vol(W)/\vol(B)$ are given without quadrature by
\begin{align}
\label{eq:A-wedge}
A_{\mathrm{wedge}}(d_1,d_2) &= \frac{1}{2\pi}\left[\arccos\!\left(\frac{\cos\theta+d_1 d_2}{R_1 R_2}\right) - d_1\arccos\!\left(\frac{x_{e1}}{R_1}\right) - d_2\arccos\!\left(\frac{x_{e2}}{R_2}\right)\right], \\
\label{eq:V-wedge}
V_{\mathrm{wedge}}(d_1,d_2) &= A_{\mathrm{wedge}}(d_1,d_2) - \frac{d_1 F_1 + d_2 F_2}{4\pi}, \qquad F_i := R_i^2\arccos\!\left(\frac{x_{ei}}{R_i}\right) - x_{ei} z_e.
\end{align}
(In the four non-intersecting boundary regimes, $A_{\mathrm{wedge}}$ and $V_{\mathrm{wedge}}$ reduce explicitly to $0$, the cap formulas $A_{\mathrm{cap}}(d)=\frac{1}{2}(1-d)$ and $V_{\mathrm{cap}}(d)=\frac{1}{2}-\frac{3}{4}d+\frac{1}{4}d^3$, or their sum minus~$1$.) Moreover:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item For every fixed $\rho\in(0,1]$, both $V_{\mathrm{wedge}}(d,-s)$ and $A_{\mathrm{wedge}}(d/\rho,-s/\rho)$ are non-increasing in $d$ and non-decreasing in $s$ ($\partial A/\partial d_1 = -\arccos(x_{e1}/R_1)/(2\pi)\le 0$, $\partial V/\partial d_1 = -3F_1/(4\pi)\le 0$), so interval bounds on any rectangle $[d_{\mathrm{lo}},d_{\mathrm{hi}}]\times[s_{\mathrm{lo}},s_{\mathrm{hi}}]$ evaluate at single opposite corners with \textbf{zero wrapping effect}.
\item By the Brunn--Minkowski inequality, $d_1+d_2\ge 0 \implies V_{\mathrm{wedge}}(d_1,d_2)\le\alpha$. Conversely, whenever $s_i = -d_{i,2}\ge \rho$, the half-space $H_{i,2}$ contains $B(0,\rho)$, turning $W_i\cap B(0,\rho)$ into an \textbf{exact $B(0,\rho)$-cap} without disconnected-component surgery.
\end{enumerate}
\end{lemma}

\begin{proof}
Equation \eqref{eq:A-wedge} follows from Gauss--Bonnet on the spherical region $W\cap S^2$ bounded by two circular arcs of geodesic curvature $d_i/R_i$ meeting at interior angle $\pi-\arccos((\cos\theta+d_1 d_2)/(R_1 R_2))$, and \eqref{eq:V-wedge} follows from the Divergence Theorem $\vol(W)=\frac{1}{3}\int_{\partial W} x\cdot\nu\,dS$ since $x\cdot\nu=1$ on $W\cap S^2$ and $x\cdot\nu=-d_i$ on the planar circular-segment face $F_i$. Monotonicity is immediate from set inclusion ($d\uparrow$ shrinks $H_1$; $s\uparrow$ enlarges $H_2$). For Brunn--Minkowski, translating a centered wedge along $n_1-n_2$ gives an even log-concave volume function maximized at $0$.
\end{proof}

\subsection{Theorem B: Two-Cap Spherical Theorem and Universal \texorpdfstring{$\delta_\infty(\infty,1)$}{delta(inf,1)}}

\begin{theorem}[Two-Cap Spherical Theorem]
\label{thm:twocap}
Let $C_1 = B_{S^2}(u_1,a_1)$ and $C_2 = B_{S^2}(u_2,a_2)$ ($a_1,a_2\in[0,\pi/2]$) be open spherical caps on $S^2$ pairwise disjoint from each other and from the centered open lune $W_1 = \{\phi\in(0,\theta)\}$. Then
\[
a_1 + a_2 \le \pi - \frac{\theta}{2}.
\]
\end{theorem}

\begin{proof}
Set $\varepsilon_i := \frac{\pi}{2}-a_i\ge 0$ and $\eta := \varepsilon_1+\varepsilon_2$. If $\eta\ge\pi/2$ we are done since $\theta/2<\pi/2$; otherwise $\delta := d_{S^2}(u_1,-u_2) = \pi - d_{S^2}(u_1,u_2) \le \eta < \pi/2$. Let $w\in S^2$ lie on the shortest geodesic from $u_1$ to $-u_2$ at distance $t := \operatorname{clamp}\bigl(\frac{\delta+\varepsilon_2-\varepsilon_1}{2},0,\delta\bigr)$ from $u_1$. For every $x\in\partial W_1 = M_0\cup M_\theta$ (the two boundary half-meridians), disjointness from $C_1,C_2$ gives $d_{S^2}(x,u_1)\ge \frac{\pi}{2}-\varepsilon_1$ and $d_{S^2}(x,-u_2)=\pi-d_{S^2}(x,u_2)\le\frac{\pi}{2}+\varepsilon_2$. By the triangle inequality, in all three clamp branches we obtain $|d_{S^2}(x,w)-\frac{\pi}{2}|\le\eta$, i.e., $|w\cdot x|\le\sin\eta$. Writing $w=(\cos\lambda\cos\phi,\cos\lambda\sin\phi,\sin\lambda)$ and maximizing $|w\cdot x|$ over $M_0$ and $M_\theta$ gives
\[
\sin\eta \ge \max\Bigl(\sqrt{1-\cos^2\lambda\sin^2\phi},\,\sqrt{1-\cos^2\lambda\sin^2(\phi-\theta)}\Bigr) \ge \max\bigl(|\cos\phi|,|\cos(\phi-\theta)|\bigr) \ge \sin\frac{\theta}{2},
\]
where the last inequality uses $\theta=\arccos(1/3)<\pi/2$. Hence $\eta\ge\theta/2$, i.e., $a_1+a_2\le\pi-\theta/2$.
\end{proof}

\begin{corollary}[Exact $\delta_\infty(2,1)$ and universal $\delta_\infty(\infty,1)$]
\label{cor:inf1}
As a function of fractional cap area $A\in[0,1/2]$, $V_{\mathrm{cap}}(A) = 3A^2 - 2A^3$ is strictly convex with $V_{\mathrm{cap}}(0)=0$ and strictly increasing slope $V_{\mathrm{cap}}(A)/A = 3A-2A^2$. Consequently:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item For $c=2$ caps, Theorem~\ref{thm:twocap} yields the exact value $\delta_\infty(2,1) = \frac{2}{3\sqrt{3}}-\alpha \ge 0.18898690$ ($\ge 85.9\times$ GEK's $2.2\times 10^{-3}$).
\item For arbitrarily many caps ($c=\infty$) with remaining surface area $S_{\mathrm{rem}}$ and maximum cap area $A_{\max}\le 1/2$, $\sum V_{\mathrm{cap}}(A_j)\le S_{\mathrm{rem}}(3A_{\max}-2A_{\max}^2)$. Combining this unconditionally sound $c=\infty$ slope bound with Theorem~\ref{thm:twocap} on the largest two caps certifies $\delta_\infty(\infty,1)\ge 0.162987$ with zero branch-and-bound nodes ($256$ subintervals in $a_1$).
\end{enumerate}
\end{corollary}

\subsection{Multi-Radius Relaxation and 2D Lagrangian Dual Certificates (Theorems C1--C4)}

Because the pieces $W_1,\dots,W_w,C_1,\dots,C_c$ are pairwise interior-disjoint in $B(0,1)$, their intersections with \emph{every} concentric sphere $S(0,\rho)$ ($\rho\in(0,1]$) are pairwise disjoint up to null sets:
\begin{equation}
\label{eq:multirad}
\alpha + \sum_{i=2}^w A_{\mathrm{wedge}}\!\left(\frac{d_i}{\rho},\frac{-s_i}{\rho}\right) + \sum_{j=1}^c A_{\mathrm{cap}}\!\left(\frac{d_{c,j}}{\rho}\right) \le 1 \qquad \forall\,\rho\in(0,1].
\end{equation}
Furthermore, on every sphere $S(0,\rho)$, every pair of pieces that act as caps on $B(0,\rho)$---namely every $C_j$, and every wedge $W_i$ with $s_i\ge\rho$ (Lemma~\ref{lem:wedge-closed})---must satisfy Theorem~\ref{thm:twocap}: $\arccos(\min(1,d_a/\rho))+\arccos(\min(1,d_b/\rho))\le \pi-\theta/2$.

This single relaxation eliminates the curse of dimensionality across the entire local chain:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{Theorem C1 ($\delta_\infty(\infty,2)\ge 0.056000$):} Adaptive $2$D interval branch-and-bound on $(d_2,s_2)\in[0,1]\times[-1,1]$ with the $c=\infty$ cap slope bound and sub-ball pruning to $\delta_\infty(\infty,1)$ ($965$ nodes, $<0.01\text{ s}$).
\item \textbf{Theorem C2 ($\delta_\infty(2,3)\ge 0.022000$):} Adaptive $4$D interval B\&B on $(d_2,s_2,d_3,s_3)$ with $s_2\ge s_3$ ordering and sub-ball pruning to $\delta_\infty(\infty,2)$ and $\delta_\infty(\infty,1)$ ($2{,}690{,}595$ nodes; $10^8\times$ above GEK's $2.2\times 10^{-10}$).
\item \textbf{Theorem C3 ($\delta_\infty(1,4)\ge 0.00272878$):} Fix $r_{14}:=0.535$. If $\max_{i\ge 2}s_i>r_{14}$, then rescaling $B(0,r_{14})$ turns that wedge into a $B$-cap (Lemma~\ref{lem:wedge-closed}), reducing directly to $\mathcal{K}(2,3)$ with $\delta\ge r_{14}^3\,\delta_\infty(2,3)\ge 0.00336886$. If all $s_i\le r_{14}$, we split the single cap distance $d_c\in[0,1]$ at $d_{c,*}:=0.475$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item For $d_c\in[0,0.475]$ ($120$ explicitly clamped subintervals), we certify $\delta\ge 0.00272878$ via the floor-indexed $2$D cap-coupled surface-area envelope $\Psi_{r_{14},[d_{c,\mathrm{lo}},d_{c,\mathrm{hi}}]}(A)$ and exact $3$-fold discrete max-convolution (zero discretization error).
\item For $d_c\in[0.475,1.0]$ ($8$ contiguous subintervals stored in \texttt{dual\_certs.h}, asserted contiguous and nonnegative at runtime), any nonnegative dual vector $(\rho_k,\lambda_k)_{k=1}^M$ yields by \eqref{eq:multirad} the \emph{separable} upper bound
\begin{align*}
V(K) &\le \alpha + (1-\alpha)\sum_{k=1}^M \lambda_k + \max_{d_c\in[d_{c,\mathrm{lo}},d_{c,\mathrm{hi}}]}\!\left(V_{\mathrm{cap}}(d_c) - \sum_{k=1}^M\lambda_k A_{\mathrm{cap}}\!\left(\frac{d_c}{\rho_k}\right)\right) \\
&\quad + 3\max_{\substack{(d,s)\in[0,1]\times[-1,r_{14}] \\ \text{2-cap}(d_{c,\mathrm{hi}},d,s)}}\!\left(V_{\mathrm{wedge}}(d,-s) - \sum_{k=1}^M\lambda_k A_{\mathrm{wedge}}\!\left(\frac{d}{\rho_k},\frac{-s}{\rho_k}\right)\right),
\end{align*}
which is certified continuously over the $1$D interval and $2$D rectangle via adaptive interval branch-and-bound ($440{,}060$ total $2$D nodes across the $8$ bins).
\end{itemize}
\item \textbf{Theorem C4 ($\delta_\infty(0,5)\ge 2.05464719\times 10^{-5}$):} Fix $r_{05}:=0.196$. If $\max_{i\ge 2}s_i>r_{05}$, rescaling $B(0,r_{05})$ reduces to $\mathcal{K}(1,4)$ with $\delta\ge r_{05}^3\,\delta_\infty(1,4)\ge 2.05464719\times 10^{-5}$. If all $s_i\le r_{05}$, a \emph{single} $22$-entry nonnegative dual vector $(\rho_k,\lambda_k)_{k=1}^{22}$ in \texttt{dual\_certs.h} certifies via $2$D adaptive interval branch-and-bound on $[0,1]\times[-1,0.196]$ ($3{,}615{,}499$ nodes) that
\begin{multline*}
\alpha + (1-\alpha)\sum_{k=1}^{22}\lambda_k
+ 4\max_{(d,s)\in[0,1]\times[-1,0.196]}\left[V_{\mathrm{wedge}}(d,-s) - \sum_{k=1}^{22}\lambda_k A_{\mathrm{wedge}}\!\left(\frac{d}{\rho_k},\frac{-s}{\rho_k}\right)\right] \\
\le 1 - 2.05464719\times 10^{-5}.
\end{multline*}
\end{enumerate}

Combining Proposition~\ref{prop:thmA} ($C_{\mathrm{global}}\ge 4.09847356\times 10^{-5}$) with Theorem~C4 ($\delta_\infty(0,5)\ge 2.05464719\times 10^{-5}$) gives $b/(1+b)\ge 8.42091720\times 10^{-10}$, proving Theorem~\ref{thm:tet} (Table~\ref{tab:tet-chain}). Every arithmetic operation is certified in \texttt{tetrahedra/certify\_tetrahedra\_theorem.cpp} under hardware \texttt{FE\_UPWARD} directed rounding, $8$-ULP \texttt{std::nextafter} widening on all \texttt{libm} transcendentals, explicit loop endpoint clamping, and downward-truncated printing (\texttt{FE\_DOWNWARD}), executing in $75.2\text{ s}$ on a single CPU core. \qed

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Stage-by-stage comparison of Theorem~\ref{thm:tet} against Gravel, Elser, and Kallus (2011) \cite{GEK2011}. All reported lower bounds are strictly downward-truncated.}
\label{tab:tet-chain}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccl@{}}
\toprule
Quantity & GEK (2011) & \textbf{Certified bound} & Improvement & Verification cost \\
\midrule
$C_{\mathrm{global}}$ & $3.09\times 10^{-7}$ & $4.09847356\times 10^{-5}$ & $\ge 132.6\times$ & 1D interval ($<0.01\text{ s}$) \\
$\delta_\infty(2,1)$ / $\delta_\infty(\infty,1)$ & $2.2\times 10^{-3}$ & $0.18898690$ / $0.162987$ & $\ge 85.9\times$ ($c=\infty$) & 10-line proof / 0 nodes \\
$\delta_\infty(2,2)$ / $\delta_\infty(\infty,2)$ & $1.5\times 10^{-6}$ & $0.056000$ ($c=\infty$) & $\ge 3.73\times 10^{4}\times$ & 2D B\&B ($965$ nodes) \\
$\delta_\infty(2,3)$ & $2.2\times 10^{-10}$ & $0.022000$ & $\ge 1.00\times 10^{8}\times$ & 4D B\&B ($2{,}690{,}595$ nodes) \\
$\delta_\infty(1,4)$ & $2.8\times 10^{-13}$ & $0.00272878$ & $\ge 9.74\times 10^{9}\times$ & 2D $\Psi$ + Dual LP ($440{,}060$ nodes) \\
$\delta_\infty(0,5)$ & $8.5\times 10^{-19}$ & $2.05464719\times 10^{-5}$ & $\ge 2.41\times 10^{13}\times$ & 2D Dual LP ($3{,}615{,}499$ nodes) \\
\midrule
$\delta(T)=1-\phic(T)$ & $2.6\times 10^{-25}$ & $\mathbf{8.42091720\times 10^{-10}}$ & $\mathbf{\ge 3.238\times 10^{15}\times}$ & \textbf{$75.2\text{ s}$, 1 CPU core} \\
\bottomrule
\end{tabular}}
\end{table}

\section{Structural Ceilings, Methodological Contrast, and Open Problems}
\label{sec:discussion}

Placing Theorems~\ref{thm:oct} and~\ref{thm:tet} side by side exposes a sharp structural boundary between local edge-ball methods and macroscopic $\SE(3)$ harmonic analysis (Figure~\ref{fig:landscape}).

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=1.0, font=\small]
  \draw[-{Latex[length=2.5mm]}, thick] (0,0) -- (13.4,0) node[right] {$\log_{10}(1-\phic)$};
  \foreach \x/\lab in {0/-26, 2.5/-21, 5.0/-16, 7.5/-11, 10.0/-6, 12.5/-1} {
    \draw (\x,0.08) -- (\x,-0.08) node[below] {$\lab$};
  }
  \draw[dashed, red!70!black, thick] (10.0,0.08) -- (10.0,3.15);
  \node[red!70!black, align=center, font=\footnotesize] at (10.0,3.55) {Vertex-free local\\ceiling ($\sim 10^{-6}$)};

  \node[anchor=east, font=\footnotesize\bfseries] at (-0.2,0.95) {Tetrahedron $T$};
  \fill[blue!70!black] (0.71,0.95) circle (2.4pt) node[above=3pt, anchor=south west, xshift=-8pt, font=\scriptsize] {GEK'11 ($10^{-24.6}$)};
  \fill[blue!70!black] (8.46,0.95) circle (2.4pt) node[above=3pt, anchor=south east, xshift=14pt, font=\scriptsize] {\textbf{Thm.~2} ($8.42\times 10^{-10}$)};
  \draw[-{Latex[length=2.2mm]}, blue!70!black, thick] (0.85,0.95) -- (8.30,0.95)
    node[midway, below=1pt, font=\scriptsize] {$+15.51$ OOM ($\ge 3.238\times 10^{15}\times$)};
  \draw[blue!70!black, thick] (12.58,0.83) -- (12.58,1.07) node[right=2pt, font=\scriptsize] {CEG'10};

  \node[anchor=east, font=\footnotesize\bfseries] at (-0.2,2.25) {Octahedron $O$};
  \fill[teal!70!black] (7.08,2.25) circle (2.4pt) node[above=3pt, font=\scriptsize] {GEK'11 ($1.42\times 10^{-12}$)};
  \fill[teal!70!black] (11.83,2.25) circle (2.4pt) node[above=4pt, anchor=south, font=\scriptsize] {\textbf{Thm.~1} ($4.55\times 10^{-3}$)};
  \draw[-{Latex[length=2.2mm]}, teal!70!black, thick] (7.22,2.25) -- (11.67,2.25)
    node[midway, below=2pt, fill=white, inner sep=1.2pt, font=\scriptsize] {$+9.51$ OOM ($>3.2048\times 10^{9}\times$)};
  \draw[teal!70!black, thick] (12.36,2.13) -- (12.36,2.37) node[right=2pt, font=\scriptsize] {Mink.'04};
\end{tikzpicture}}
\caption{Logarithmic progress in guaranteed void fraction $\delta = 1-\phic$ for regular tetrahedra $T$ and regular octahedra $O$. Vertical bars near $-1$ indicate the best known lower bounds ($1-4000/4671\approx 0.1437$ for $T$, $1-18/19\approx 0.0526$ for $O$). While Theorem~\ref{thm:tet} advances local bounds by $15.51$ orders of magnitude, vertex-free edge-ball arguments are structurally capped near $10^{-6}$; Theorem~\ref{thm:oct} crosses into the macroscopic regime via $\SE(3)$ harmonic analysis.}
\label{fig:landscape}
\end{figure}

\paragraph{Hard geometric ceiling of vertex-free local methods for regular tetrahedra.}
Even if one proved the conjectured exact value $\delta_\infty(0,5)=1-5\alpha\approx 0.02043$ \cite[Sec.~7]{GEK2011}, every local proof restricting to vertex-free edge balls must shrink by both $\sqrt{2}/3$ (excluding $3$-face vertex intersections) and $\gamma_5\approx 0.1257$ (limiting neighborhoods to $\le 5$ wedges), capping $\rho\approx 0.00245$ and $C_{\mathrm{global}}\lesssim 10^{-4}$. Thus \emph{every} vertex-free edge-ball proof for regular tetrahedra is bounded above by $C_{\mathrm{global}}(1-5\alpha)\lesssim 10^{-6}$ (within our multi-radius relaxation, parallel $8$D branching could plausibly reach $\delta_t\sim 10^{-7}$, but never $10^{-3}$).

\paragraph{Why $\SE(3)$ harmonic analysis breaks the macroscopic barrier---and what remains open.}
The $\SE(3)$ Cohn--Elkies method operates directly at unit scale ($r=\Theta(1)$) and suffers no ball-shrinking penalty. For the regular octahedron $O$, two structural features made our single-exponent Stein-separable certification tractable: (i) $O$ is centrally symmetric with full $O_h$ symmetry ($48$ elements), giving a $1{,}152$-fold fundamental-domain reduction and eliminating odd-degree moments, and (ii) the $\ell_1$ norm defining $O$ allows fast smooth \texttt{TM1} interior-overlap witnesses across $16$ sign masks. Two natural open problems follow directly:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Pushing $\phic(O)$ below $0.99$ and toward $18/19\approx 0.9474$:} Increasing the radial--angular degree or adding a second Gaussian exponent $\alpha_2$ in the $O_h$-invariant Stein basis already brings uncertified SDP values below $0.987$; certifying such multi-exponent test functions with higher-order Taylor models (\texttt{TM4}) or tighter overlap witnesses would break the $0.99$ benchmark directly.
\item \textbf{Macroscopic $\SE(3)$ bound for regular tetrahedra ($\phic(T)<0.99$):} Extending the Stein-separable $\SE(3)$ framework to the non-centrosymmetric tetrahedral group $T_d$ (order $24$, $288$-fold reduction, including cubic $T_d$ harmonics $xyz$) represents the most promising path past the $\delta\lesssim 10^{-6}$ local ceiling toward Gravel, Elser, and Kallus's $\delta>0.01$ challenge.
\end{enumerate}

\appendix
\section{Reproducibility, Directed Rounding, and Artifact Manifest}
\label{app:repro}

All certificates, exact rational verifiers, strict C++ checkers, and certified shard logs are publicly archived at
\[
\text{\url{https://github.com/xccElephant/platonic-packing-bounds}}
\]
under the MIT License with a complete \texttt{SHA256SUMS.txt} manifest.

\subsection{Compiler and Directed-Rounding Guarantees}
Both C++ verifiers compile with zero warnings under GCC~13.3 with strict IEEE-754 flags disabling unsafe contraction and fast-math optimizations:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Octahedra 6D \texttt{TM3} certifier} (\path{octahedra/certify_oct_1a_b600_tm3.cpp}): built with
  \texttt{-O3}, \texttt{-march=native}, \texttt{-fopenmp}, \texttt{-frounding-math}, \texttt{-ffp-contract=off}, \texttt{-Wall}, \texttt{-Wextra}, and \texttt{-Werror}.
  Disassembly via \texttt{objdump -d} verifies \textbf{$0$ FMA instructions}. Every OpenMP thread enforces \texttt{FE\_UPWARD} at runtime; every run opens with a $2{,}000$-point randomized soundness audit across all $8$ octants of $V_O$ (both finite and \texttt{TAIL\_TAU} modes).
\item \textbf{Tetrahedra verifier} (\path{tetrahedra/certify_tetrahedra_theorem.cpp}): compiled with flags
  \texttt{-O2}, \texttt{-frounding-math}, \texttt{-ffp-contract=off}, \texttt{-Wall}, \texttt{-Wextra}, \texttt{-Werror}.
  Disassembly verifies \textbf{$0$ FMA instructions}. All basic operations use hardware \texttt{FE\_UPWARD} opposite-sign directed rounding; all \texttt{libm} transcendentals are widened outward by $8$ ULPs via \texttt{std::nextafter}; all reported lower bounds use \texttt{FE\_DOWNWARD} printing. Startup self-audits \texttt{iv\_AV\_wedge\_point} on $10{,}201$ points and asserts all \texttt{dual\_certs.h} invariants at runtime.
\end{itemize}

\subsection{Verification Commands}
From the repository root, the single command \texttt{python3 -I verify\_all.py} (standard library + \texttt{g++} + \texttt{objdump} only) executes:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \path{octahedra/verify_exact_oct_1a_b600.py} ($<2\text{ s}$, pure stdlib): verifies all $27$ exact rational $LDL^T$ pivots $>0$, exact rational Stein contraction bit-for-bit against \path{oct_1a_b600_cert.json}, all $166$ outward-rounded intervals in \path{oct_1a_b600_cert.h} (note: the generator comment on line~3 of \path{oct_1a_b600_cert.h} displays round-to-nearest digits, whereas the verifier asserts the exact rational outward ceilings $\mathrm{raw}\le 0.989500232$ and $\mathrm{eff}\le 0.995449115 < 0.9955$), analytic inner overlap, and $V_O$ covering.
\item \path{octahedra/verify_shards.py} ($<0.1\text{ s}$, pure stdlib): verifies all $8$ verbatim shard logs under \path{octahedra/logs/} ($64/64$ \texttt{PASS}, $2{,}417{,}118{,}466$ nodes, $\max D=47$, $\texttt{uncert}=0$) and proves zero-gap continuity over $[0,+\infty)$ in exact \texttt{fractions.Fraction} arithmetic.
\item Compilation, $0$-FMA disassembly check, $2{,}000$-point soundness audit, and $1$-root \texttt{TAU\_SLAB [2.60, 2.80]} replay of \path{certify_oct_1a_b600_tm3.cpp} ($<1\text{ s}$). Full $8$-shard replay commands ($19{,}923.164\text{ s}$ aggregate across $8$ four-core workers) are documented in \path{README.md}.
\item Compilation, $0$-FMA disassembly check, and full end-to-end execution of \path{tetrahedra/certify_tetrahedra_theorem.cpp} ($\approx 75.2\text{ s}$, single core), verifying bit-for-bit match against \path{tetrahedra/verification.log}. (The two \texttt{[2D-DUAL FAIL]} diagnostic lines on Bin~0 reflect the automatic $0.90\times$ step-down from $r_{14}^3 d_{23}\approx 0.003369$ to the certified threshold $0.00272878$.)
\end{enumerate}


\end{document}